%% file: main.tex
\documentclass[acmsmall,screen,nonacm]{acmart}
\usepackage{listings}
\usepackage{booktabs}
\usepackage{xspace}
\renewcommand\footnotetextcopyrightpermission[1]{}
\hypersetup{pdfproducer={pdfTeX}}

\input{numbers_v2}
\lstdefinelanguage{lean}{
  morekeywords={theorem,def,by,fun,let,in,have,intro,simp,structure,inductive,match,with,where,open,namespace,end,import},
  sensitive=true, morecomment=[l]{--}, morestring=[b]"}
\newcommand{\code}[1]{\texttt{#1}}
\begin{document}

\title{Proof-Carrying Modernization: LLM Translations of COBOL Batch Programs, Each Proved Against the Original in Lean}

\author{Tejasvi Singh Tomar}
\email{}

\begin{abstract}
\input{sec-abstract}
\end{abstract}

\maketitle

\input{sec-intro}
\input{sec-example}
\input{sec-stack}
\input{sec-migration}
\input{sec-trust}
\input{sec-further}

\input{sec-related}
\input{sec-limits}
\input{sec-conclusion}

\section*{Data Availability}
The artifact~\cite{fvtechreport} (\url{https://doi.org/10.5281/zenodo.23996137}) contains the technical report, with
the full text of the study, every re-check and the kernel replay behind each result; the source snapshots of our
semantics, tools and proofs at the versions named in Appendix~\ref{app:pins} and the technical report; the pre-registrations and the deviation log; and the summaries and hash lists of the checks. The LaTeX source of this paper
is at \url{https://github.com/tejasvi/proof-carrying-modernization}.

\section*{Acknowledgements}
Generative AI tools were used to write code, run analyses and draft text; the author directed the work and takes full
responsibility for its content.

\bibliographystyle{ACM-Reference-Format}
\bibliography{refs}

\appendix
\input{sec-appendix}

\end{document}

%% file: numbers_v2.tex
\newcommand{\aTheorems}{16}            %
\newcommand{\aMutants}{100}            %
\newcommand{\aMutantsRust}{50}
\newcommand{\aMutantsJava}{50}
\newcommand{\aMutantsErr}{97}         %
\newcommand{\aMutantsTimeout}{3}      %
\newcommand{\aRustBound}{2^{28}}       %
\newcommand{\aJavaBound}{2^{27}}       %
\newcommand{\aCobolLines}{2,878}       %
\newcommand{\aStatements}{20}         %
\newcommand{\aTranslCalls}{191}        %
\newcommand{\aTranslUsd}{50.57}
\newcommand{\aaRuns}{92}
\newcommand{\aaFirstDiff}{32}          %
\newcommand{\aaFirstDiffPct}{35}       %
\newcommand{\aaPlainDiff}{20}          %
\newcommand{\aaPlainN}{42}
\newcommand{\aaGuideDiff}{10}          %
\newcommand{\aaGuideN}{47}
\newcommand{\aaBuildFail}{12}          %
\newcommand{\aaNotPass}{43}            %
\newcommand{\aaCollating}{31}          %
\newcommand{\aaVerifLang}{12}          %
\newcommand{\aaUninit}{6}              %
\newcommand{\eAllInUsd}{3,130}     %
\newcommand{\eCoreHMeasured}{52}        %
\newcommand{\eCleanCoreH}{7.9}  %
\newcommand{\eProofLines}{54,413}         %
\newcommand{\cirDiffCases}{175}      %
\newcommand{\cirDiffMatch}{174}
\newcommand{\tsCorpusProgs}{138}       %
\newcommand{\tsCorpusReject}{40}       %
\newcommand{\jimDiff}{41}            %
\newcommand{\tsFmtChecks}{1{,}854{,}483} %
\newcommand{\tbCobSem}{4,461}    %
\newcommand{\tbCobFe}{3,468}     %
\newcommand{\tbCobLoader}{1,137} %
\newcommand{\tbJavaSem}{2,180}   %
\newcommand{\tbJavaLib}{4,961}   %
\newcommand{\tbJavaRows}{449}    %
\newcommand{\tbJavaFe}{1,543}    %
\newcommand{\tbCSem}{2,578}      %
\newcommand{\tbCLib}{1,285}      %
\newcommand{\tbCModels}{102}     %
\newcommand{\tbCFe}{3,150}       %
\newcommand{\tbTsSem}{5,283}     %
\newcommand{\tbTsBuiltins}{98}   %
\newcommand{\tbTsFe}{10,287}     %
\newcommand{\tbRustLib}{14,899}  %

%% file: sec-abstract.tex
Large language models translate legacy code quickly, but a translation can differ from the original on inputs that no
test exercises. We show that LLM translations of whole, unmodified COBOL programs into Rust and Java can be proved in
Lean~4 to behave like our semantics of the originals on every admissible input: a bounded number of well-formed
records, among other premises. The COBOL semantics is executable; it computes record layouts, decimal arithmetic and
file handling from our front end's output for the unmodified source. For the eight standalone batch programs of AWS
CardDemo covered by that front end, all \aTheorems{} translations are proved, as equivalences for Rust and as
refinements with partial correctness for Java. The statements are generated from the programs except for a few small
parts, LLM agents write the proofs, and Lean's kernel checks them. Before any proof, \aaFirstDiffPct\% of the first
running translations differed from our semantics of the original on a generated input, and no proof found a difference
that this testing had missed.

%% file: sec-intro.tex
\section{Introduction}
\label{sec:intro}

Large organisations still run batch jobs written in COBOL, and many of them plan to move this code to Java or to
memory-safe languages such as Rust. Large language models now write such translations quickly. The translations, however,
can be wrong in ways that are easy to miss: a sort order that follows Unicode instead of EBCDIC, a field read before it
is set, or a total that the original program carries from one record to the next. Testing finds many of these
defects, but a test suite exercises only the inputs that someone thought to write down. When a translation replaces the
original, the question is whether the two programs behave the same on every input.

A proof answers that question only if its statement, the meaning of both programs and the proof itself can be
trusted. For a whole program, a statement written by hand can be as wrong as the translation it is meant to check.
The meaning matters above all for the COBOL program, in which record layouts, decimal arithmetic, the EBCDIC
collating order and file handling all decide the outcome. And the proof of a whole program is long. We address
each in turn. For the \aTheorems{} migration theorems, a generator writes each statement from the COBOL program and the translation's
interface; only three
small input domains and the model of one assembler routine are written directly, by LLM agents, and the generator itself belongs to the trusted base. The COBOL side is an executable Lean semantics of our front end's
output for the unmodified source, which we check by differential testing and on the NIST COBOL85 suite in GnuCOBOL's conventions for characters and signs. The IBM conventions used in the theorems are tested only in an
exploratory run, with gaps listed in Section~\ref{sec:limits}. LLM agents write the proofs, but Lean's kernel checks
every one of them, so no proof step has to be trusted.

We apply this to AWS CardDemo, a public mainframe application, and take the eight batch programs of CardDemo that run
on their own and are covered by our COBOL front end. A language model translates each program to Rust and to Java in a
repair loop, and nobody edits its output (Section~\ref{sec:migration}). For each of the \aTheorems{} translations we
prove in Lean~4~\cite{lean4} that it behaves like our semantics of the original COBOL program on every \emph{admissible}
input: records whose fields fit their declared formats, bounded in number, together with the further premises listed in Section~\ref{sec:example}. For Rust
the theorem is an equivalence of the two programs' outcomes: the lines they display, the records they write and rewrite
(compared as field values decoded by the COBOL program's layouts), whether they end abnormally, that is, abend, and the
return code where the program sets one. For
Java it is a refinement with partial correctness: whenever the COBOL run is safe, no Java run goes wrong, and every
Java run that terminates matches the COBOL outcome.

All \aTheorems{} translations are proved. For three Java programs, the proved translations come from a second style
guide, which we introduced after the proofs of those programs' first-guide translations had stalled. In the agents' checks, the unchanged proof of a theorem fails to check or times out when any of the \aMutants{} seeded
mutants replaces its translation (Section~\ref{sec:trust}). The translation runs also show how the model
goes wrong. In \aaFirstDiff{} of the \aaRuns{} runs (\aaFirstDiffPct\%), the first version that ran disagreed with our
semantics of the COBOL program on some generated input. Testing on the semantics found every behavioural error we know
of, and none of the 16 proofs exposed a further difference. Instead, the proofs required bounds on the number of records and
corrections to some of the statements.

Our verification stack (Section~\ref{sec:stack}) also has semantics for C and C++, through ClangIR, and for a subset of
TypeScript. Section~\ref{sec:further} summarises its uses on code that was not translated from COBOL: Rust ports of C
code, fuzzing harnesses, library commits, random samples and Apache Thrift. There the results are more limited, and
the technical report~\cite{fvtechreport} gives them in full.

Our contributions are:
\begin{itemize}
\item Proved migration: \aTheorems{} kernel-checked theorems that relate LLM translations of the eight standalone
CardDemo batch programs covered by our front end to our semantics of the unmodified COBOL programs on every admissible
input, with mostly generated statements and a mutation test of the theorems (Sections~\ref{sec:example}
to~\ref{sec:trust}).
\item A measurement of LLM translation errors in this batch layer, by prompt and language, in which each behavioural
error is witnessed by an input on which the translation and the original disagree (Section~\ref{sec:migration}).
\item Lean semantics for COBOL, C and C++, Java and a TypeScript subset, joined by one notion of simulation and each tested against a reference implementation (Sections~\ref{sec:stack} and~\ref{sec:trust}); Section~\ref{sec:limits} summarizes their known defects.
\end{itemize}
Section~\ref{sec:example} works through one program, Section~\ref{sec:stack} describes the stack, and
Section~\ref{sec:migration} reports the migration study. Section~\ref{sec:trust} states what the theorems rely on and
how we tested the semantics, and Section~\ref{sec:further} summarises the further uses. Sections~\ref{sec:related}
and~\ref{sec:limits} discuss related work and the limitations.

%% file: sec-example.tex
\section{A Running Example}
\label{sec:example}

CBACT04C is the monthly interest calculator of CardDemo, 552 non-comment lines of COBOL. It reads a file of balances, one record
per account and transaction category, sorted by account. For each new account it reads the account record and the
card cross-reference record. For each balance it looks up an interest rate in the disclosure-group file, keyed by the
account's group, the transaction type and the category. When that key is missing, the program displays two lines and
retries with the group \texttt{DEFAULT}. It then computes the monthly interest as balance times rate divided by 1200 (Section~\ref{sec:limits} discusses how
our semantics places this quotient), adds it to a running total and writes an interest transaction. When the account number changes, it adds the total to
the account's balance, zeroes the cycle credit and debit, and rewrites the account record. A missing account, a missing
cross-reference record or a missing \texttt{DEFAULT} rate ends the run with an abend.

CardDemo's sample data never finds a rate on the first try. All 50
accounts in the sample account file have a blank group, and the disclosure-group file holds only the groups
\texttt{A000000000}, \texttt{DEFAULT} and \texttt{ZEROAPR}. So every sample run takes the \texttt{DEFAULT} path. The program also has a defect. The call that rewrites the last account sits in a branch that the loop never reaches,
so the last account's interest is written as a transaction but never added to its balance. This defect was reported upstream as CardDemo
issue~\#64~\cite{carddemo64}. A faithful translation has to keep it. The theorems below say that the
proved translations do.

\begin{figure}
\begin{lstlisting}[language=lean,basicstyle=\footnotesize\ttfamily]
theorem rust : ∀ (tcat xref acct disc : List (List FVal)) (link : List FVal)
    (clk : List UInt8),
  (∀ v ∈ tcat, TranCatBalRecord.Valid v) → ... → (∀ v ∈ disc, DisGroupRecord.Valid v) →
  ExternalParms.Valid link → CurrentDate clk →
  Domain tcat xref acct disc link →                          -- written directly
  tcat.length + xref.length + acct.length + disc.length < 2 ^ 28 →
  ∀ n, tcat.length + xref.length + acct.length + disc.length < n →
  ∀ s1 s2 s3 s4 q rclk, TcatbalFileOf s1 tcat → ... → DiscgrpFileOf s4 disc →
    ExternalParms.vals q = link → rclk.val.map (·.val) = rustLine clk →
  Equiv Rel (cbact04c_t.run s1 s2 s3 s4 q rclk)                       -- the Rust translation
            (Cobol.run CardDemo.Cbact04c { clock := fun _ => clk } (n + 60)
               (CardDemo.Cbact04c.initState
                  (Mem.write initMem 1727 (ExternalParms.encode link))
                  [(1, tcat.map TranCatBalRecord.encode), ...]))   -- the COBOL program
\end{lstlisting}
\caption{The statement for CBACT04C and its Rust translation, abridged. Everything except \texttt{Domain} is generated from the COBOL program and the translation's interface
(Section~\ref{sec:stack}).}
\label{fig:stmt}
\end{figure}

Figure~\ref{fig:stmt} shows the statement for the Rust translation, slightly abridged. The inputs are the records of
the four input files, as lists of field values, the linkage record that carries the run date, and the clock. The first
hypotheses say that each field fits its declared picture. They are generated from the record layouts of the COBOL
program, as is the hypothesis that the clock has the form of \texttt{FUNCTION CURRENT-DATE}. The clock is one value. Every read of it in the COBOL run returns \texttt{clk}, and the Rust translation receives the same value,
converted by \texttt{rustLine}, as \texttt{rclk}. The hypothesis
\texttt{Domain} is the only one that is not generated. It asks for fewer than 999,999 balance records, with the records of
each account next to each other, as in a file read in key order. It assumes nothing about lookups. The bound of
$\aRustBound$ records in all keeps the output vectors within the range of a 32-bit \texttt{usize}, and Aeneas
(Section~\ref{sec:stack}) allows \texttt{usize} to be that narrow. The fuel $n + 60$
bounds how deeply the paragraph transitions, \texttt{PERFORM} entries and loop iterations of the COBOL run may nest, and it is
enough for the run to finish. The remaining hypotheses tie the Rust arguments to the same records: each input slice holds structs whose fields decode to the given values. Every \code{OPEN} of the COBOL run succeeds, an assumption discussed in Section~\ref{sec:trust}.

The conclusion is an equivalence up to the relation \texttt{Rel}, both defined in Section~\ref{sec:stack}. The COBOL run finishes within the fuel, without
undefined behaviour and without leaving the modelled fragment, exactly when the Rust run terminates. The Rust run then returns normally, without a panic, and the
two outcomes agree on the displayed lines, as the bytes of their EBCDIC text, on the transaction records written, on
the account records rewritten and on whether the run abends. The COBOL side is our semantics of the unmodified program. An equivalence alone would also hold between two programs that both fail, but the proof rules
this out along the way: its main lemma states that the Rust translation returns normally on every input of the domain,
with outputs given by a Lean model of the program. A \emph{composite theorem}, with exactly the hypotheses of
Figure~\ref{fig:stmt}, states in one conclusion that the COBOL run is safe, that the Rust run returns normally and that the two are
equivalent.

The Java statement has the same hypotheses, except that the bound is $\aJavaBound$ records, a margin below the $2^{31}$
elements at which the \texttt{int} size of a Java collection wraps, and except that it also assumes that the classes
of the translation are initialized. Its conclusion is the one-way refinement with
partial correctness described in Section~\ref{sec:intro}. Its composite theorem, with the same hypotheses, adds that
the COBOL run is safe, that no Java run diverges and that every Java run meets its postcondition. This composite theorem is stated on a later version of the Java
semantics, the termination version (Section~\ref{sec:stack}). We call a translation
\emph{certified} when its migration theorem and its composite theorem are proved; all 16 translations are certified.

Why insist on every admissible input? An earlier pair of statements for CBACT04C assumed instead that each keyed read finds its record. We call statements
over a narrower domain than all admissible inputs \emph{restricted}, and those over all admissible inputs
\emph{full-domain}.
The restricted statements are proved as well, but CardDemo's own data lies outside them, because on the sample data
the first disclosure-group read always misses. The mutation test (Section~\ref{sec:trust}) shows the difference. One
mutant of the Rust translation drops the \texttt{DEFAULT} retry and abends at once when the account's group has no
rate. Take an account whose group has no rate for a category while \texttt{DEFAULT} has one. The original writes an
interest transaction and ends normally, whereas the mutant abends. The proof of the full-domain theorem fails on this
mutant. The proof of the restricted theorem still checks against it, since the restricted domain never reaches the
retry. The Java translation's full-domain theorem rejects the corresponding Java mutant as well.

%% file: sec-stack.tex
\section{The Verification Stack}
\label{sec:stack}

The stack has three layers: semantics for each language, a relational layer that states and proves that two programs
behave the same, and an orchestrator that applies both to whole repositories. Each semantics runs on the unmodified
output of a front end, so a theorem is about the code as the front end sees it rather than about a hand transcription of it. We call
the versions of our semantics used for the migration theorems (Appendix~\ref{app:pins}) the \emph{migration versions}.

\subsection{Semantics on front-end output}

\paragraph{COBOL\@.} Our COBOL semantics is called coblean. A front end reads the COBOL source with its copybooks, expands \code{COPY \dots{} REPLACING}, resolves
names and writes a JSON representation. Everything else is computed in Lean from that file: data layout, offsets,
encodings, \code{REDEFINES} overlays, level-88 values and the intermediate-scale rules of arithmetic. Working storage
is a byte array in which a field is a range of bytes with a format. The codecs cover \code{DISPLAY} in EBCDIC or ASCII,
packed decimal, binary under the truncation options and native binary. Arithmetic is exact, with COBOL's rounding modes
and size errors, and \code{MOVE} implements padding, justification and numeric editing. Control flow covers every form
of \code{PERFORM}, including \code{THRU} with IBM's return-slot semantics, \code{GO TO} and sections. Files are
sequential or indexed with IBM's file-status codes, and an unhandled I/O error abends. A run is deterministic and has
a fuel bound. Running out of fuel, leaving the modelled fragment and behaviour that COBOL leaves undefined (an
overlapping \code{MOVE}, a subscript out of range) are not outcomes but going wrong. Abends, including
\code{CALL 'CEE3ABD'}, are outcomes, since a rewrite has to reproduce them. For proofs, the main tactic executes a program
symbolically, merges the two branches of an \code{IF} into one state with conditional fields, and tracks value
intervals so that truncation tests disappear when a value fits. A loop over a file is replaced by its result, by
induction over the records with an invariant.

\paragraph{Java.} JimpleLean gives a semantics to Jimple, the typed three-address code that Soot~\cite{soot} produces
from Java bytecode. A command parses Soot's output at elaboration time and defines the program as a Lean term. The
state holds a heap, static fields, class-initialization states and monitors. Method selection follows the JVM
specification, exceptions raised by the JVM are objects dispatched through the trap table, and class initialization is
lazy, in the order of the Java Language Specification. Library types are Lean types: a \code{String} is a list of
UTF-16 code units and a \code{List} is a Lean list. Where the JDK leaves behaviour unspecified, the semantics is
nondeterministic, and anything outside the models goes wrong. Because the semantics is big-step, it cannot
observe divergence, so its verification conditions state partial correctness. The condition generator is proved
sound against the semantics. A later version of JimpleLean, which we call the \emph{termination} version, adds a termination calculus, also proved sound (Section~\ref{sec:migration}).

\paragraph{Rust.} We do not define a Rust semantics. Instead, Charon and Aeneas~\cite{aeneas} translate a Rust crate into a pure
Lean model in which a function returns a result, a panic or divergence. Integer overflow, out-of-bounds indexing and
\code{Vec} capacity are checked in the model and panic as in a debug build, and we trust this translation.

\paragraph{C and C++.} cirlean works on ClangIR~\cite{clangir}, the MLIR dialect that Clang emits before lowering, in
which loops, scopes and cleanups are still explicit. Memory consists of blocks of structured values, and a pointer is a
block with a path of member and element steps. Undefined behaviour is detected and counts as going wrong: signed overflow, out-of-range access,
use after free, reads of indeterminate values, writes to read-only blocks and accesses through stale container
pointers. Library models cover \code{std::vector}, \code{std::string} and parts of the C library. A symbolic executor
with invariant-based loop rules proves the judgement \code{Returns}, which states total correctness. Every function can
live in its own Lean module, and a proof then depends only on its function and the contracts of its callees.

\paragraph{TypeScript.} StrictTS defines a statically typed subset of TypeScript and emits Lean through the TypeScript
compiler API. Its representation is intrinsically typed, and evaluation therefore has no type errors. Numbers are IEEE
doubles, strings are UTF-16 code units, and promises, \code{async} functions and the event loop are part of the
semantics.

\subsection{Relating programs}

A Lean type class gives each semantics two predicates: \code{Runs c o}, running \code{c} can end with the observable
outcome \code{o}, and \code{Safe c}, running \code{c} cannot go wrong. Simulation and equivalence are defined once for
any two such semantics:
\begin{lstlisting}
def Sim (R : OT → OS → Prop) (t : T) (s : S) : Prop :=
  Safe s → Safe t ∧ ∀ ot, Runs t ot → ∃ os, Runs s os ∧ R ot os
def Equiv (R : OT → OS → Prop) (t : T) (s : S) : Prop :=
  Sim R t s ∧ Sim (fun os ot => R ot os) s t
def EquivOn (Bad : X → Prop) (R : OT → OS → Prop) (f : X → T) (g : X → S) : Prop :=
  ∀ x, ¬ Bad x → Equiv R (f x) (g x)
\end{lstlisting}
Each instance fixes what going wrong means. For COBOL it is running out of fuel, an unsupported statement or an
undefined result. For Rust it is divergence, since a panic is an observable outcome. For C++ it is undefined behaviour
or divergence. At the migration version, a Java target gives only partial correctness, as divergence is invisible to its big-step semantics. The termination
version adds total correctness (Section~\ref{sec:migration}).
\code{EquivOn} excludes a set of inputs \code{Bad}. Its contrapositive says that the two programs can differ only on
\code{Bad}, which is the shape of a bug fix when \code{Bad} is the set of inputs on which the old version went wrong.

\paragraph{Generated statements.} For the migration study, a generator writes each statement from four inputs: the
translation's interface (which parameter holds which COBOL file, record or linkage item); the representation of the
COBOL program, from which it derives the record layouts and the validity predicate of each field; the form of the
COBOL-side theorem (its fuel); and the initial storage of the program. It emits the statement of
Figure~\ref{fig:stmt}: one quantified list of field values per input file; validity hypotheses; the record bound; the
optional domain (not generated); the relations between the arguments of the translation and the COBOL records; and the
conclusion with the outcome relation. This relation, \code{Rel}, compares the displayed lines as EBCDIC text, the records written
and rewritten per file, decoded by the layouts of the COBOL program, and the abend flag, plus the return code where
the program sets one. The parts of the trusted statement that are not generated are the domains of Table~\ref{tab:programs} and
one model: CBACT01C calls COBDATFT, an assembler routine of 84 lines, and the routine's meaning on the COBOL side is
a Lean model written from its source. The model leaves out the error path of the routine, on which the call is unsupported; a run
that reaches it therefore goes wrong rather than producing an outcome.

\paragraph{How a migration proof goes.} A proof has three parts. The first is a theorem of coblean that gives the
outputs of the COBOL run as a function of the input records, for every input of the domain. Its proof executes the
program symbolically with the tactic described above: an \code{IF} becomes one state with conditional fields, value intervals remove the truncation tests where a value fits, and each loop over a file is replaced by its result through an induction over
the records with an invariant. The second part relates these outputs to the translation. For Rust, loop invariants over
the Aeneas extraction show that the extracted function returns the same outputs and never panics on the domain; for
Java, verification conditions at the statement indices of the Jimple method body show the same for every terminating
run. Glue lemmas relate the encodings on the way: zoned decimal against \code{i64}, EBCDIC text against Latin-1 bytes,
and records against structs or classes. The proofs for five of the eight programs also pass through a field-value model
of the program in Lean, shared by both languages. The third part instantiates \code{Equiv} for Rust and \code{Sim} for Java with the outcome relation of the statement,
and closes the statement from the first two parts. For CBACT04C in Rust, for example, a glue theorem derived from
coblean's all-input theorem states that the COBOL run ends with \code{GOBACK} or with abend 999 and that its displayed
lines, written transactions, rewritten accounts and abend flag are those of a Lean model of the program. A
specification proved over the Aeneas extraction states that the Rust run returns the same outputs of that model and
never panics. A final theorem derives the generated statement from these two facts and from a lemma that relates the
Latin-1 bytes of the Rust output to the EBCDIC text; since both runs are deterministic, both directions of \code{Equiv} reduce to equal outputs. The Lean model of
the program and the glue lemmas are proved rather than trusted, because the generated statements do not mention them; an error in them can make a
proof fail but cannot make a theorem wrong. The theorems are named \code{EquivLean.Modernize.\textit{Prog}.Rust.rust} and
\code{EquivLean.Modernize.\textit{Prog}.Java.java} in the artifact, those over all admissible inputs of CBACT04C and
CBTRN02C under \code{Cbact04c.Every} and \code{Cbtrn02c.Any}, and Table~\ref{tab:effort} gives the size of each proof.

\subsection{The orchestrator}

For the studies of Section~\ref{sec:further}, an orchestrator, veriforch, applies the semantics to whole repositories.
It extracts the call graph, gives each function its own Lean module and works from the leaves upwards. A function
that uses a construct outside its semantics is recorded as blocked, with the reason. Statements come in two kinds.
Mechanical statements are produced without a model, for example a test run from the module's initial memory or the
statement that a Java method throws only what it declares. Model-stated statements, such as contracts, are
kernel-checked as well but reported separately. An LLM proposes contracts, invariants and proof scripts, and a
candidate counts only if Lean checks it and the claimed theorem uses only the standard axioms. A function that cannot
be proved does not block its callers: its contract becomes a hypothesis of each caller, and the caller's result is then
reported as conditional. Proofs are cached under a key of the function body, the callee contracts and the library
version, so an unchanged function is not re-proved.

For a change, the same machinery gives each changed function one of four verdicts: \code{equivalent}, that is,
\code{Equiv} over the well-typed inputs of the function;
\code{changed\_only\_where\_old\_unsafe}, that is, \code{EquivOn} with \code{Bad} the inputs on which the old version is
unsafe; \code{behaviour\_changed}, with a distinguishing input found by running both versions on the semantics; and
\code{unknown}. The first two are kernel-checked theorems.

\paragraph{Who did the work.} Our proofs, our own tools (the semantics, front ends and orchestrator) and the runs come
from LLM agents, each working in its own session under the author's direction. Each of our four semantics has a
maintainer session, and these sessions can start helper agents for larger proofs. The session that runs the
orchestrator starts further agents that write contracts and proofs directly in Lean where the orchestrator's own model
calls fall short. Coordinating sessions assign the work and collect the results. The costs we report are taken from the usage records of these sessions and, for the orchestrator's own model calls, from its
usage logs and unit records.

%% file: sec-migration.tex
\section{Certified Migration of the Batch Layer}
\label{sec:migration}

CardDemo has 44 COBOL programs. By a source-text rule (no CICS, DB2 or IMS calls), 14 of them are batch programs,
and our front end covers 10 of these. Of the other four, CBEXPORT and CBIMPORT declare
their record key outside the file's record, which our front end does not accept and IBM's manual does not allow. COBSWAIT, which reads from
\code{SYSIN}, and CSUTLDTC are covered only by later snapshots (Section~\ref{sec:cbstm03}). The study takes the eight that run on their own.
Table~\ref{tab:programs} lists them; together they have \aCobolLines{} non-comment lines of COBOL, not counting
copybooks. The remaining two, CBSTM03A and CBSTM03B, form a pair: CBSTM03A reads its four input files only through calls to the subroutine
CBSTM03B and writes its two report files itself. We left this pair out of the translation study, and
Section~\ref{sec:cbstm03} reports the theorems proved about it later.

\begin{table}
\caption{The eight programs, the part of each statement that is not generated, and the proved translations. ``v$k$'' is the
attempt within its run that produced the proved translation; ``g2'' marks the second Java style guide. Each proved
translation is the final version of the run of its guide with input-generator seed 1. All other
hypotheses are generated: field validity, the clock form, and the record bounds $\aRustBound$ (Rust) and $\aJavaBound$
(Java).}
\label{tab:programs}
\footnotesize
\begin{tabular}{@{}lp{0.27\linewidth}rp{0.27\linewidth}ll@{}}
\toprule
Program & What it does & Lines & Domain (not generated) & Rust & Java \\
\midrule
CBACT01C & copies accounts to three files & 358 & none$^{a}$ & v3 & v1 g2 \\
CBACT02C & lists the card file & 129 & none & v1 & v1 \\
CBACT03C & lists the card cross-references & 130 & none & v2 & v1 \\
CBACT04C & computes monthly interest & 552 & $<$ 999,999 balances, grouped by account & v3$^{b}$ & v1 \\
CBCUS01C & lists the customer file & 130 & none & v1 & v1 \\
CBTRN01C & checks transactions against cards and accounts & 415 & none & v1 & v1 \\
CBTRN02C & posts the daily transactions & 619 & $< 10^9$ transactions$^{c}$ & v2 & v2 g2 \\
CBTRN03C & prints the transaction report & 545 & $< 10^7$ transactions, a date parameter & v1 & v2 g2 \\
\bottomrule
\end{tabular}

\smallskip
\footnotesize $^{a}$CBACT01C calls the assembler routine COBDATFT, whose COBOL-side meaning is a model written directly from its source
(Section~\ref{sec:trust}). $^{b}$The first attempt of this run failed because the runner's resource cap killed the
extraction, not because of the model's output. $^{c}$Implied by the record bound; it is the hypothesis of the
COBOL-side theorem, whose transaction and reject counters have nine digits.
\end{table}

\subsection{Translation protocol}
\label{sec:protocol}

Each program is translated in a loop with a fixed protocol. Every attempt is one model call. The first attempt sends
the COBOL source, its copybooks and a style guide for the target language. The guide is the same for every program.
It fixes the shape of the result: one entry point that takes the records of each input file and returns the
displayed lines, the records written and rewritten, and an abend flag. It restates IBM Enterprise COBOL's file-status
rules, gives a naming rule for record fields, and restricts the code to the subset accepted by the verifiers (for
Rust, loops over indices and no iterator adapters, closures or strings). It also asks the model to reproduce the
program's quirks and defects. Each later attempt sends back the current translation with either the compiler's
message or up to three counterexamples. A counterexample is a generated input on which the translation's output
differs from that of the COBOL program under our semantics, sent together with both outputs. Nothing else goes back, neither
hints about causes nor edits by a person. A version passes when it agrees with the COBOL run on 60 fresh cases and on every earlier
counterexample. It must then agree on 300 further fresh cases. A run ends when a version passes this final check,
after 10 attempts, or when it has spent \$15. Each guided translation runs both natively and inside the verifier: Java on
the JVM and in JimpleLean's interpreter, Rust natively and through its Aeneas extraction evaluated in Lean.

A plain arm asks only for an idiomatic Java or Rust translation, with the input and output contract needed to run
it. Its translations use real file I/O, which is outside the languages of the verifiers. They run natively and serve only to measure errors. For three Java programs we proved translations made with a second version of the Java guide.
It adds four rules on structure: each search over a file's records in its own helper method, no large constant
tables, little state carried across the main loop, and output text built with a \texttt{StringBuilder}. The
translations from the first guide passed testing as well, but their proofs were not completed.

Every proved source equals, byte for byte, the final version of its run in the translation records. The Java bytecode and the Jimple imported by the proofs regenerate identically from these sources. All \aStatements{}
generated statements regenerate identically as well: one per program and language, and a second,
restricted one for CBACT04C and CBTRN02C. Three of the four restricted statements are proved. For the Java
translation of CBTRN02C, only the full-domain statement was proved.

\subsection{Results}

All \aTheorems{} theorems are proved, use only Lean's standard axioms and pass the kernel replay and the mutation test
(Section~\ref{sec:trust}). Each Rust proof also shows that the translation returns normally on every input
of its domain.

The need for full-domain statements arose on the COBOL side. Proving the COBOL programs on all admissible inputs brought up three
paths that are easy to leave out: CBACT04C's \texttt{DEFAULT} retry, which CardDemo's own data always takes; the \texttt{NEXT SENTENCE} in CBTRN03C, which ends the report at the first transaction
dated outside the requested range; and the abend of CBTRN02C on a repeated transaction id. The statements in
Table~\ref{tab:programs} cover all three, and Section~\ref{sec:trust} shows two Rust mutants that the full-domain statements reject and the restricted ones
accept.

The translations keep the defects of the original programs, as the theorems require. CBACT04C never adds the last account's interest to its balance (reported as CardDemo
issue~\#64~\cite{carddemo64}). At end of file, CBTRN03C adds the last
transaction's amount to the totals a second time (described in CardDemo pull request~\#32~\cite{carddemo32}). CBACT01C sets the cycle debit of its output record only when the
account's own debit is zero. An account with a debit therefore inherits the value written for the previous one.

\paragraph{Termination of the Java translations.} The Java theorems above state partial correctness. The termination
version of JimpleLean adds a calculus that uses loop variants. Its soundness theorem
(\code{TermVC.mterm}) derives the semantic termination predicate \code{MTerm} from the conditions of the calculus,
under the contracts of the callees. \code{MTerm} holds when every execution terminates, whatever the nondeterministic choices. With
this calculus, on the termination version, all eight Java translations are also proved totally correct. For every input admitted by the migration theorem, one theorem per program states \code{MTerm} for the Java program, and a total-correctness version of the migration
theorem, proved from that theorem, states that an execution exists and that every execution ends normally with the outputs related to the COBOL run by the migration theorem. So no Java run diverges, and every run matches the COBOL outcome. These
theorems belong to a separate commit that uses the termination version of the Java semantics. The migration theorems also check
in that commit, and the results above refer to the earlier version.

\subsection{How the model went wrong}

Table~\ref{tab:errors} summarizes the \aaRuns{} counted runs: 8 programs, two languages, the plain arm and the first
guide with seeds 1 to 3, and the second Java guide with seed 1. The plain arm does not apply to CBACT01C, whose
output record has a packed field outside the contract of that arm. One guided Rust run of CBACT04C is left out, because the runner's resource cap killed its first attempt
(Table~\ref{tab:programs}, note b). That run produced the proved translation, so 15 of the 16 proved translations
come from the counted runs. Every run ended with a
passing version. The first version that ran differed from the COBOL program
on some generated case in \aaFirstDiff{} runs (\aaFirstDiffPct\%, 95\% interval [26, 45]). The rate was
\aaPlainDiff{}/\aaPlainN{} with the plain prompt and \aaGuideDiff{}/\aaGuideN{} with the first guide. With the guide,
\aaBuildFail{} of the 23 first Rust versions did not build, because Charon or Aeneas rejected a construct. Counting
first attempts instead of first running versions, \aaNotPass{} of the 92 did not pass: the \aaBuildFail{} that did not
build and 31 that differed. The two arms differ in more than the guide, since the translations of the plain arm read
and write real files instead of using the interface of the verifier. The differing first versions also cluster by
program: none for CBACT01C, CBCUS01C and CBTRN01C, but 11 of the 13 runs of CBTRN03C and 8 of the 13 of CBTRN02C had one.
The study was not pre-registered, and its intervals treat the runs as independent and are therefore too narrow.

\begin{table}
\caption{Translation errors over \aaRuns{} runs. ``Differed'': the first version that ran differed from the COBOL
program on a generated case. Collating sequence: causes marked fixed whose kind is the collating sequence, labelled after the runs from a fixed
list of 15 kinds. Intervals are Wilson intervals over runs treated as independent.}
\label{tab:errors}
\small
\begin{tabular}{lrrrr}
\toprule
Arm, language & Runs & Differed & First version did not build & Collating sequence \\
\midrule
plain, Java & 21 & 7 & 0 & 6 \\
plain, Rust & 21 & 13 & 0 & 11 \\
guide 1, Java & 24 & 6 & 0 & 8 \\
guide 1, Rust & 23 & 4 & 12 & 4 \\
guide 2, Java & 3 & 2 & 0 & 2 \\
\midrule
all & 92 & 32 (35\%, [26, 45]) & 12 & 31 \\
\bottomrule
\end{tabular}
\end{table}

The causes were labelled after the runs, from a fixed list of 15 kinds. For each run whose repairs fixed behaviour, further model calls named the causes that each diff fixed: one call per
run in 30 of the 32 runs, 37 calls in all. These calls saw the COBOL program and, for the repairs, the version before
each, the diff and the counterexamples. Each repair that only fixed a build failure, in the 12 guided Rust runs whose first version did
not build, was labelled from its build error, without a model call. The repair loop never saw these labels.
Of the 50 causes marked fixed in the 52 repairs, \aaCollating{} are the collating sequence: the model had compared or
sorted alphanumeric fields in Unicode order where the mainframe uses EBCDIC. Next come constructs outside
the verifier's language (\aaVerifLang{}, all guided Rust) and uninitialized storage (\aaUninit{} causes in 4 repairs). No repair was
labelled rounding, truncation, sign, file status or control flow.

Three findings concern the checking itself. First, for every guided translation, the native run and the verifier's execution agreed on all cases of all attempts, so any discrepancy was also visible on the formal semantics. The translations of
the plain arm ran only natively. Second, take the 10 first versions from seed 1 (plain arm and first guide) that failed on generated inputs. The
records of the translation runs, which we did not re-run, show that none of them differs from the original when run on
CardDemo's own sample data. Third, no proof found a behavioural difference that testing had missed (0 of 16). Instead, the proofs found two things that tests cannot reach. The statements needed
bounds on the number of records, so that collection sizes fit a 32-bit \texttt{usize} in Rust and \texttt{int}
indices in Java. And some statements had to be corrected, for example to model the JVM's class initialization for a
translation that reads a static table, or to pad a \texttt{READ INTO} a record shorter than the file's. In all, the
generator and the domains of the eight programs changed in 26 commits after their first versions (CBTRN03C's first
domain counts as its first version). The sessions that wrote the generator and the domains classified each change against the earlier
statement of the same program, in a list that accompanies the paper: 9 made statements
weaker (the record bounds, premises that the translation's classes are initialized, and the domains of the restricted
statements), 6 made them stronger, mostly by widening a domain to every admissible input, and 11 were neutral (first
statements of further programs and of Rust, new features, representation changes, a superseded change, and fixes of
statements that were ill-formed before any proof). The same list also covers CBSTM03B.

\subsection{The pair CBSTM03A and CBSTM03B}
\label{sec:cbstm03}

The pair CBSTM03A and CBSTM03B, which the translation study left out, is covered by later theorems on the migration version of the COBOL semantics. COBOL-side theorems give a call of CBSTM03B, and a run of CBSTM03A with
CBSTM03B linked, by functional models of their outputs. They assume, among other premises, record lengths and keys of the expected forms, a
fixed model of the z/OS address space that CBSTM03A inspects, and successful opens. For the pair, they also assume a
nonempty transaction file sorted by card, with at most 50 card groups of at most 10 records each, whose customers and accounts are all found. This assumption makes the pair's main theorem restricted in the sense of Section~\ref{sec:example}, and
two more theorems give the abend when a customer or account is missing. Run under GnuCOBOL without the walk through
the address space, the pair writes the same 1,212 account-statement records and 6,082 HTML records as our semantics.

Both programs then went through the translation protocol (Section~\ref{sec:protocol}), in runs that are not part of the statistics
above. Theorems with mostly generated statements relate the first-guide translations of CBSTM03B to the COBOL call, by
an equivalence for Rust and by a refinement with partial correctness for Java. Further theorems relate the Rust and the first-guide Java translations of CBSTM03A to the linked pair on every
input in a stated domain, including the runs that abend; the Java one states partial correctness. Their relation leaves out the 11 lines displayed by the walk through the address space, and their domain, the address-space model, the
patterns of those lines and the map from files to record layouts are written directly. The theorems of this subsection are \emph{exploratory}: they lie outside the planned studies and the pre-registrations
(Appendix~\ref{app:prereg}); those for CBSTM03A are proved on later versions of our packages
(Appendix~\ref{app:pins}).
Composite theorems, for CBSTM03B's Java translation and for these two translations of CBSTM03A, add the safety of the COBOL
run and the normal termination of the translation. Two exploratory theorems on later snapshots of coblean cover CSUTLDTC and COBSWAIT on the COBOL side. They leave the external routines called by these programs arbitrary, and they
allow faults named in the theorems. With them, 12 of CardDemo's 14 batch programs have a theorem on the COBOL side. The
technical report~\cite{fvtechreport} states every hypothesis of these theorems.

\subsection{Cost and effort}
\label{sec:effort}

The model calls of all translation runs, in every arm and seed, and of the labelling of root causes cost
\$\aTranslUsd{} over \aTranslCalls{} calls; the runs that produced the 16 proved translations cost between \$0.08 and
\$1.30 each (Table~\ref{tab:effort}). The proofs cost far more. By the usage records of the sessions that did it, the proof work cost about \$\eAllInUsd{} in model usage from its
start until shortly before its proofs were frozen. This figure includes the shared bridges and the COBOL side but not
the earlier development of the semantics and the bridges. The Lean builds and checks logged in two of the three proof
sessions took at least \eCoreHMeasured{} core-hours, part of them for the tiny-regex-c port
(Section~\ref{sec:c2rust}). A clean build of all migration proofs,
with the libraries of the semantics already built, takes \eCleanCoreH{} core-hours on one core. The program-specific
modules have \eProofLines{} lines of Lean, 1,233 of them generated statements, against \aCobolLines{} lines of COBOL. No person wrote any of these Lean lines.

\begin{table}
\caption{Size of the proofs and cost of the translations, per program. Lean lines are non-blank, non-comment lines of
the program-specific modules in the import closure of each theorem; shared lines (model, glue, domain) serve both
languages. A module that several programs' theorems import counts in each of their rows and once in the last row. Translation cost: model calls of the run that produced the proved translation.}
\label{tab:effort}
\footnotesize
\begin{tabular}{@{}lrrrrrrr@{}}
\toprule
 & COBOL & \multicolumn{4}{c}{Lean lines} & \multicolumn{2}{c}{Translation \$} \\
\cmidrule(lr){3-6}\cmidrule(l){7-8}
Program & lines & Rust & Java & shared & statements & Rust & Java \\
\midrule
CBACT01C & 358 & 1,286 & 2,296 & 1,149 & 98 & 0.69 & 0.32 \\
CBACT02C & 129 & 226 & 600 & 745 & 70 & 0.08 & 0.09 \\
CBACT03C & 130 & 241 & 1,008 & 188 & 71 & 0.16 & 0.10 \\
CBACT04C & 552 & 4,224 & 9,519 & 2,336 & 306 & 1.30 & 0.45 \\
CBCUS01C & 130 & 225 & 893 & 188 & 70 & 0.10 & 0.11 \\
CBTRN01C & 415 & 729 & 2,298 & 261 & 145 & 0.23 & 0.21 \\
CBTRN02C & 619 & 3,880 & 10,364 & 2,907 & 326 & 0.95 & 1.10 \\
CBTRN03C & 545 & 2,768 & 7,030 & 1,720 & 147 & 0.52 & 1.00 \\
\midrule
all, each module once & 2,878 & 13,579 & 33,222 & 6,379 & 1,233 & 4.03 & 3.38 \\
\bottomrule
\end{tabular}
\end{table}

%% file: sec-trust.tex
\section{What the Theorems Rely On}
\label{sec:trust}

A kernel-checked theorem is only as good as its statement and its trusted base. This section lists both for the
migration theorems, reports how we tested the semantics, and describes three checks of the theorems: axioms, kernel
replay and a mutation test. We re-checked every number in this paper on a frozen copy of the artifacts. The exceptions are numbers taken from
the records of the sessions that produced the results, and for each of these we name its source.

\subsection{Trusted base}

Each theorem relies on Lean's kernel and its three standard axioms (\code{propext}, \code{Classical.choice},
\code{Quot.sound}), and on what the definitions mean. Table~\ref{tab:trust} lists, per language, the front end that
turns source text into Lean terms, the semantics, the library models and how we tested the semantics. Tactics, lemmas
and program logics are not in it, since the kernel checks everything they produce. For Rust, the trusted base includes
Aeneas's translation, which we test only through our own programs: the native runs of the Rust translations and of the
tiny-regex-c port (Section~\ref{sec:c2rust}) agreed with their Aeneas extractions on every generated case, while the
jsmn and Adler-32 ports were compared with the C code only in native runs.

By contrast, the binary-level proofs about OSS-Fuzz harnesses by the company Theorem~\cite{theoremossverify} rely on a
smaller trusted base. Because
they are about the compiled binary, neither the compiler nor the library sources are part of it. They trust a model of
a Linux process that runs RISC-V code (a model its authors call best effort and not complete), the tools that load a
binary into it, and the Rocq kernel. Our trusted base is larger. It includes a front end, a semantics and library
models per language, and Aeneas's translation of Rust. In return, our theorems are about the source program as our front ends present it, not about a compiled binary. They cover
undefined behaviour that the binary does not show (Section~\ref{sec:ub}), and they relate programs written in different
languages.

For the migration theorems, the statement fixes what is claimed and therefore has to be read. The generated part
follows one template for all programs, whereas the part that is not generated, listed in Table~\ref{tab:programs},
consists of the input domains and the model of the assembler routine COBDATFT. The statement generator, the
definitions of \code{Equiv}, \code{Sim} and \code{Rel}, the record encoders and these parts that the agents wrote
directly are therefore trusted as well. Agents read them during our checks, and we have no record of a line-by-line
review by a person. Last, the theorems abstract file I/O. Each input file is the list of its records, and each output is
the list of records written or rewritten; the semantics represents an indexed file as a list in ascending key order
with unique keys, a documented limit. The file statuses of the semantics are those of operations on these lists, such as end
of file, a missing or duplicate key and the logic errors of IBM's status table, and those reported by the environment for a failing \code{OPEN}. In the migration statements the environment lets every \code{OPEN} succeed, and the
semantics assumes that I/O never fails for physical reasons.

\begin{table}
\caption{What the theorems trust, per language, at the versions of Appendix~\ref{app:pins} and
Table~\ref{tab:fidelity}. Lean lines count
the files that define the language (syntax, values, memory or data layout, evaluation rules, number and string models)
and the library models.}
\label{tab:trust}
\footnotesize
\setlength{\tabcolsep}{4pt}
\begin{tabular}{@{}p{0.12\linewidth}p{0.26\linewidth}p{0.17\linewidth}p{0.20\linewidth}p{0.16\linewidth}@{}}
\toprule
& Front end & Semantics & Library models & Tested against \\
\midrule
COBOL & our front end (\tbCobFe{} lines of Python), Lean loader (\tbCobLoader{} lines) & \tbCobSem{} Lean lines &
\code{CEE3ABD} (an abend); \code{COBDATFT}, from its assembler source & Tables~\ref{tab:fidelity}--\ref{tab:suites} \\
Java & \code{javac} (JDK 17), Soot 4.7.1, our Jimple reader (\tbJavaFe{} lines) & \tbJavaSem{} & \tbJavaRows{}
library methods (\tbJavaLib{} lines) & Tables~\ref{tab:fidelity}--\ref{tab:suites} \\
Rust & Charon \code{de8736f}, Aeneas \code{fdebf20} & Aeneas's library, \tbRustLib{} lines with its lemmas & in Aeneas's library &
native runs \\
C/C++ & ClangIR (llvm-project \code{4955d32b}), our CIR reader (\tbCFe{} lines) & \tbCSem{} & \tbCModels{} library
operations (\tbCLib{} lines) & Tables~\ref{tab:fidelity}--\ref{tab:suites} \\
TypeScript & our front end on the TypeScript 5.9.3 compiler (\tbTsFe{} lines of TypeScript) & \tbTsSem{}, built-ins
included & \tbTsBuiltins{} built-in operations & Tables~\ref{tab:fidelity}--\ref{tab:suites} \\
Statements & the statement generator & \code{Equiv}, \code{Sim}, \code{Rel}, record encoders & the domains and the
COBDATFT model, written directly & mutation test \\

\bottomrule
\end{tabular}
\end{table}

\subsection{Testing the semantics}
\label{sec:validation}

Table~\ref{tab:fidelity} lists the differential tests of each semantics against a reference implementation, and
Table~\ref{tab:suites} two existing collections of test programs and, under a pre-registration, random mutants of
the semantics. The COBOL differential tests run the representation with GnuCOBOL's character set and sign conventions. The theorems
use IBM's conventions, the \emph{IBM variant} of the representation, and only an exploratory run of the same testers
covers it. That run, on 964 generated and hand-written programs of its own, finds no disagreement and declines 11 of them as
outside the modelled subset; some programs agree only up to a negative packed zero or at the same abend. Section~\ref{sec:limits} lists what
the run leaves untested.

The Java and C++ suites were also run at versions other than those of Table~\ref{tab:fidelity}. At the migration version of the Java semantics, 2 of the 41 JVM programs stop at a method without a model. All 41 agree at each later version that we tested. These are the versions of the table, of a sample of Thrift functions in the technical report and of the joint build
(Appendix~\ref{app:pins}), and the termination version. The C++ suite gives the result of the table at five other versions used for C and
C++ theorems that we report. At the earlier version of the first sample run and the security-fix studies, it
had 167 cases, of which 166 agree and 1 is reported as undefined behaviour. Other results, among them some of the re-checks in the technical report, use versions not covered by these runs.

\begin{table}
\caption{Differential tests of the semantics against reference implementations, for COBOL at the coblean snapshot
\code{20261024T2306Z} of the migration theorems and for the others at the versions of the second run on random
samples: cirlean \code{d9ae8e5}, JimpleLean \code{20261025T0300Z} and StrictTS \code{44d6b9b}.}
\label{tab:fidelity}
\footnotesize
\begin{tabular}{@{}p{0.11\linewidth}p{0.15\linewidth}p{0.36\linewidth}p{0.30\linewidth}@{}}
\toprule
Semantics & Reference & Suite & Result \\
\midrule
COBOL & GnuCOBOL 3.2 & random arithmetic, \code{MOVE} and \code{IF} programs, \code{TRUNC(STD)}: 200 & 200 agree (5 only
up to the stored sign) \\
COBOL & GnuCOBOL 3.2 & the same generator, \code{TRUNC(BIN)}: 200 & 198 agree; 2 differ (binary items beyond their \code{PICTURE}, not claimed) \\
COBOL & GnuCOBOL 3.2 & random \code{PERFORM}/\code{GO TO} programs: 100 & 88 agree, 12 declined (recursive or
abandoned \code{PERFORM}) \\
COBOL & GnuCOBOL 3.2 & front end on random programs: 100 arithmetic, 60 control flow & 100 agree (2 only up to a sign);
58 agree, 2 declined \\
COBOL & GnuCOBOL 3.2 & sequential and indexed files: 100; \code{UNSTRING}, \code{INSPECT}, \code{STRING}: 60 each & all
agree (one at the same abend) \\
COBOL & GnuCOBOL 3.2 & CBSTM03A with CBSTM03B on CardDemo's data, without the z/OS walk & both output files equal,
1,212 and 6,082 records \\
C++ & native & \cirDiffCases{} cases (arithmetic, control flow, RAII, exceptions, classes, containers, the C library) &
\cirDiffMatch{} agree, 1 reported as undefined behaviour, none differs \\
Java & JVM (JDK 17) & \jimDiff{} programs & all agree; at the migration version, 39 agree and 2 stop at a method without
a model \\
TypeScript & Node 22 & \tsCorpusProgs{} programs; \tsCorpusReject{} programs outside the subset; \tsFmtChecks{} checks
of number formatting and string methods & all agree; all rejected; no mismatch \\
\bottomrule
\end{tabular}
\end{table}

\begin{table}
\caption{Collections of test programs and mutants of the semantics. The NIST programs ran at the coblean snapshot of the migration theorems and the LLVM programs at cirlean
\code{ffab71e}. Intervals are 95\% Wilson intervals.}
\label{tab:suites}
\footnotesize
\begin{tabular}{@{}p{0.11\linewidth}p{0.15\linewidth}p{0.30\linewidth}p{0.36\linewidth}@{}}
\toprule
Semantics & Reference & Suite & Result \\
\midrule
COBOL & GnuCOBOL 3.2 & NIST COBOL85: 309 programs of six modules (pre-registered) & 84 pass; 152 outside the subset;
46 fail; 25 front-end errors; 1 undefined behaviour; 1 timeout. In the 130 that run to the end, 2,419 of 2,525 test verdicts agree \\
C & native & LLVM test programs: 177 with the reference status natively, of 200 drawn (pre-registered) & 95 same
status (53.7\%, 46.3--60.9); 3 another; 25 undefined behaviour (7 confirmed); 31 outside the subset; 13 \code{exit};
10 timeouts. With a verdict: 95 of 123 (77.2\%, 69.1--83.8) \\
all & differential tests & 30 random mutants of each semantics (pre-registered) & killed: C 7, Java 16, COBOL 15, TypeScript 20; COBOL front end 18 \\
COBOL, Java, C & differential tests & extended suites on 30 fresh mutants each & killed, new suite against old: COBOL 21 vs 19; front end 23 vs 21; Java 24 vs 20; C 24 vs 10 (23 without one
memory-limit kill) \\
\bottomrule
\end{tabular}
\end{table}

\paragraph{The test programs.} None of the constructs that make NIST programs fail or end with errors occurs in the
eight programs of the migration theorems. Because the front end of our version would stop every program at its first
report line, a \code{WRITE \dots{} ADVANCING} statement, these runs treat that statement as a plain \code{WRITE}. Of the 46 failures, 34 are caused by constructs dropped by the front end with only a warning, 33 of them declaratives. Six, in statements with
\code{NOT ON SIZE ERROR} but no \code{ON SIZE ERROR}, arise from IBM's documented rule that a size error without an
\code{ON SIZE ERROR} phrase stores the truncated result, where GnuCOBOL and the suite leave the receiving item unchanged.
The others are due to three front-end bugs, a defect of the semantics in \code{INSPECT}, a file status that our version
could not express and an earlier program that did not run. In an exploratory census, later snapshots pass more of the suite (technical report).
Because our C semantics does not model printed output, the LLVM comparison covers only the exit status and the absence of undefined behaviour. Of the 25 stops at undefined behaviour, the sanitizer confirms 7, and in the others the semantics is
stricter than C or has a gap; our version also reports \code{exit} as undefined behaviour. The three mismatches are due to a front-end bug in hexadecimal floating-point constants of type \code{float} or \code{long double} (the ClangIR of
our theorems contains no such constant), to type punning through a union (Section~\ref{sec:limits}) and to C++ dynamic initializers, which the semantics does not run. Two of the ten timeouts follow a change to the interpreter's
stack, recorded in the deviation log (Appendix~\ref{app:prereg}). Exploratory re-runs on three later versions of the C semantics raise both the share of programs
with the reference status and the share of verdicts that match at each step (technical report).

\paragraph{Mutants of the semantics.} Each mutant changes an operator, a literal or a condition in the definitions of a
semantics, or for COBOL a rounding mode or a file-status code; it was rebuilt with its broken proofs replaced by
\code{sorry} and counted as killed when some differential test failed. The survivors cluster in features the suites
barely exercise: floating-point formatting and parsing in C (13 of 23 survivors), floating-point operations in Java (9
of 14), and less common statements and clauses in COBOL; a few are equivalent to the original. Suites extended in these
areas kill more of a fresh set of 30 mutants each: for COBOL under a pre-registered addendum, for Java and C in runs that
were not pre-registered. An agent whose tool log shows that it had not seen the mutants wrote the C tests.

\subsection{Axioms and kernel replay}

We printed the axioms of every theorem that we report as a result, from our own copies, and only the standard
axioms appear. Printing the
axioms is not enough. In a control, a false theorem added with kernel checking switched off compiled and reported no
axioms at all, and only a kernel replay rejected it. We therefore replayed, with Lean's \code{leanchecker}, every module of our packages and of Aeneas in the import closure of each such theorem, except modules that merely
import others. Where a module and its closure were byte-identical to ones replayed earlier, we reused that result. Mathlib, the packages it
depends on and Lean's core library were not replayed and are at the revisions pinned in the lake manifest. For the migration theorems, the replays cover 924 modules, together with the 68 modules of the COBOL package that
holds the COBOL-side theorems. One theorem of that package uses the native-evaluation axiom of \code{bv\_decide}. We do not report it, and it lies
outside the closure of the migration theorems. The tool that computed the import closures missed the 17 modules of
Aeneas's metaprogramming library. Byte-identical copies of these modules pass a replay for the migration, composite
and CBSTM03A theorems. For the Adler-32, jsmn and Thrift wire-format theorems of Section~\ref{sec:further}, they pass a
replay only in a later build that contains those theorems. The technical report~\cite{fvtechreport} gives the replay behind every result, including
exploratory re-checks on later versions of the semantics.

\subsection{Mutation test of the theorems}

Are the theorems vacuous, or too weak to tell a right translation from a wrong one? We seeded \aMutants{} mutants into
the proved translations, \aMutantsRust{} in Rust and \aMutantsJava{} in Java, five to eight per program and language.
Each mutant is a small edit, usually of one line. The categories are rounding mode, loop bound, truncation width,
swapped fields, and a dropped step, fallback, check or abend; a few mutants change the handling of end of file or the
state carried from one record to the next. For each mutant, a native harness runs the original and the mutant on one
admissible input and shows a difference in the output, while the original run against itself shows none. Since the
statement fixes the outputs on every admissible input, it is false for the mutant and has no proof. At the migration versions, that falsity rests on the native run, not on a Lean proof. When the extraction is
regenerated from the mutant (Aeneas for Rust, \code{javac} and Soot for Java) and checked with the unchanged statement
and proof scripts, the build of the theorem fails. It does so in every run reported by the session that ran these checks, and in each
of the six runs that we repeated. All \aMutants{} mutants are thus rejected, \aMutantsErr{} with an error and \aMutantsTimeout{} because a module did not
finish within the time limit of its run (about 30 minutes for two of them and 83 minutes
for the third). The three mutants that ran out of time are Java mutants. For each, a later exploratory Lean theorem refutes
the mutant's statement on the termination version of JimpleLean, also used by the composite theorems. That statement
is the generated one with the mutant program in place of the translation. On one input with one record per file that meets every premise, a run of the mutant ends with an outcome different
from the COBOL program's. The run is computed in the kernel by an evaluator proved sound for the Jimple
semantics.

The mutation test also checks the domains. Two mutants change the output only on inputs outside the earlier,
restricted domains: the CBACT04C mutant from Section~\ref{sec:example}, and one in which the duplicate-id abend of
CBTRN02C can no longer happen. For the Rust translations, the restricted theorems still check against both mutants,
whereas the full-domain theorems reject them.

%% file: sec-further.tex
\section{Further Uses of the Stack}
\label{sec:further}

The semantics and the orchestrator also apply to code that was not translated from COBOL. The technical report~\cite{fvtechreport} gives these studies in full and names the pre-registrations behind them; their C and C++ results depend on a C semantics with known defects (Section~\ref{sec:limits}).
\label{sec:c2rust}
The method also applies to small pieces of C code. Theorems with statements written by LLM agents relate safe Rust ports of tiny-regex-c, jsmn and zlib's Adler-32
checksum to the ClangIR of the unmodified C code (for zlib, compiled with the flags named in the technical report).
They state that the Rust code returns normally with the same results (for jsmn, the return value and the tokens that
it counts) on bounded inputs on which the C run terminates without undefined behaviour in our C semantics, under
further premises. A model translated tiny-regex-c in the same kind of loop as the COBOL programs, and agents wrote the other
two ports directly.
\label{sec:fixes}
\label{sec:refactor}
\label{sec:sample}
Elsewhere the results are weaker. Under a pre-registration, no commit among 63 security fixes of cJSON and
tiny-regex-c received a kernel-checked verdict. On a TypeScript library, a semantic diff tool proves 46 of 415 changed
functions equivalent, many of them only in restricted forms such as at one type instance, and shows 86 to differ, 76 of
them on calls that are well-typed under the declared types. This study was designed after a first look at 31 pairs, which stay in the counts, and
was not pre-registered. On pre-registered random
samples of functions from four code bases, the stack proves at most 29\% of the functions in any run, mostly against
statements that the model wrote and no person has reviewed.
\label{sec:thrift}
On Apache Thrift, the strongest result concerns the wire formats: under contracts for the transport, theorems with statements written by agents show eight departures of the C++, Java and Rust libraries from a Lean specification of the binary
and compact encodings, each confirmed on the real libraries, and in seven of them the libraries also differ from each
other. Java, for example, rejects an empty list of UUIDs, and on the real library it cannot read back any list, set or map of
UUIDs that it wrote itself.

\input{sec-ub-para}

%% file: sec-ub-para.tex
\paragraph{Undefined behaviour and fuzzing harnesses.}
\label{sec:ub}
Run on our C semantics, the test programs of tiny-regex-c and cJSON reach two cases of undefined behaviour that
GCC~15.2 builds with the default sanitizers do not show: forming a pointer one element before a string literal in
\code{matchstar}, and comparing pointers into distinct objects in \code{cJSON\_SetValuestring}~\cite{cjson919}. On the
OSS-Fuzz harnesses that Theorem proved at the binary level~\cite{theoremossverify}, agents and the orchestrator proved
in Lean~4 that, in our C semantics (where allocation always succeeds and library calls run our models), the unmodified
cJSON 1.7.18 harness terminates without undefined behaviour below $2^{61}$ bytes (proved across four versions of the
semantics, after a parse-only variant below $2^{63}$ bytes) and the unmodified yajl-ruby 1.4.3 harness does so below
$2^{31}$ bytes. Three further theorems cover copies with a small source change: with seven lines added to
\code{print\_string\_ptr} in cJSON 1.7.18~\cite{cve202616554}, the whole-harness statement holds below $2^{63}$ bytes on
64-bit and below $2^{31}$ bytes on a 32-bit build, and with one line changed in \code{yajl\_lex\_number}, that
function's contract holds across all \code{unsigned int} lengths below $2^{32}$. All of these harness theorems lie
outside the pre-registration (which covered a seed-corpus sweep and an unfinished attempt on yajl-ruby), use only
Lean's three standard axioms and pass kernel replay; the technical report gives the effort tables, the static-scan
bounds and the per-version module counts.

%% file: sec-related.tex
\section{Related Work}
\label{sec:related}

\paragraph{LLM translation with formal checks.} Several systems check LLM translations formally. Heimdall~\cite{heimdall}
migrates eBPF programs from C to Rust and checks, with symbolic execution of both binaries and Z3, that they are
equivalent on all inputs that satisfy a safety condition, for 109 of 115 programs. VERT~\cite{vert} checks LLM
translations to Rust against an oracle derived from WebAssembly, with property tests or bounded model checking.
LLMLift~\cite{llmlift} has the model write a program in a domain-specific language together with invariants and a proof
that an SMT solver checks. Browne et al.~\cite{browne} prove in Lean that LLM-generated GPU kernels match a
specification under assumptions they state, and Lazaropoulos and Paraskevopoulou~\cite{equivm} have LLM agents write Lean
refinement proofs for EVM bytecode over a semantics that passes the Ethereum conformance tests. IRONPROOF~\cite{ironproof}
checks COBOL-to-Python translations with Z3 against its own representation of the COBOL program, and reports that
proofs of that kind can disagree with GnuCOBOL. Equivalence modulo an explicit set of behaviours, as in our domains,
appears in Heimdall and in Partial Contracts~\cite{partialcontracts}. Our setting differs in the programs and in the checker. Our programs are whole unmodified COBOL programs with loops,
files, packed decimals and \code{REDEFINES}, translated into two languages, and our proofs are kernel-checked over a
COBOL semantics that is tested against GnuCOBOL. Testing a semantics
against GnuCOBOL, another implementation or a conformance suite is itself common
practice~\cite{ironproof,cobolequiv,equivm}.

\paragraph{COBOL migration and CardDemo.} Industrial COBOL-to-Java migration is validated by testing. Ferenczi et
al.~\cite{amexwitness} certify repeatable entry-replay witnesses for COBOL-to-Java migration and report that none of the
45 seeded precision or rounding mutants was killed, although the witnesses reached 35 of them, which shows how hard such
errors are to catch by tests. A Python model of COBOL numerics
has been compared with GnuCOBOL~\cite{cobolequiv}, and a formal description of COBOL's control constructs dates from
1993~\cite{baumann}. CardDemo has been analysed before. Range assertions were checked on four of its
programs~\cite{carddemo54}, and its defects are reported in issue~\#64~\cite{carddemo64} and pull
request~\#32~\cite{carddemo32}, which also describes the \code{NEXT SENTENCE} and end-of-file behaviour of CBTRN03C.
We do not claim to have found these defects. Our contribution for these programs is the theorems.

\paragraph{Errors in LLM translations.} Pan et al.~\cite{pan2024lost} classify 1,748 bugs in LLM translations between
five languages, Eniser et al.~\cite{eniser2024} measure translation to Rust on real projects with differential fuzzing,
Chang et al.~\cite{chang2025} study vulnerabilities that translation introduces, and Du et al.~\cite{du2026} study
hallucinations in code translation. Our measurement is narrower in scope. It gives rates and kinds of errors for one batch layer, where
each behavioural error comes with an input on which the translation and the original disagree, and 16 translations,
one per program and language, carry a proof.

\paragraph{Semantics in proof assistants.} For ClangIR, circe~\cite{circe} translates a list of program shapes into
Lean through a verified emitter, and VeIR~\cite{veircir} has an integer-only \code{cir} dialect. Java bytecode is
verified through Soot's Jimple in ByteBack~\cite{bytebackfm}, and K-Java~\cite{kjava} tested an executable Java
semantics against the JDK on far more programs than we did. Tarski and Thales~\cite{thales} give JavaScript a Lean
semantics, and LemmaScript~\cite{lemmascript} translates annotated TypeScript to Dafny or Lean. Aeneas~\cite{aeneas}
and Charon~\cite{charon} give us Rust. We found no mechanized COBOL semantics in a proof assistant before ours.

\paragraph{Relational verification.} Language-parametric equivalence is not new. Keq~\cite{keq} and Ciob\^ac\u{a} et
al.~\cite{ciobaca} relate programs across two semantics, and SAW~\cite{saw} has proved C and Java code equivalent
since 2013. Lock-step loop rules are standard~\cite{refinemonadic,l4v,compcert,sewell}, as is regression
verification of changes within one language~\cite{godlinstrichman,reve,symdiff}. Alive2~\cite{alive2} lets a target
differ from its source only where the source has undefined behaviour, which is the shape of our \code{EquivOn}
verdicts.

\paragraph{Other uses of verification.} That compiled code need not show source-level undefined behaviour is well
known~\cite{wang2012ub,stack2013}, and kcc~\cite{kcc} detects examples of all 77 categories of core-language undefined
behaviour in C11. Proofs about OSS-Fuzz harness binaries~\cite{theoremossverify} rule out the errors that the sanitizer
builds detect, and their authors state that errors the sanitizers cannot detect are not excluded;
Section~\ref{sec:ub} shows two such cases in the projects' own tests. Code-level proofs have run in continuous
integration at AWS~\cite{s2n2018,chong2020}, DiffKemp~\cite{diffkemp} checks semantic equivalence between versions of
large C projects, Sarker et al.~\cite{sarker2026} quantify the impact of CVE patches symbolically, and verification
results have been cached across runs~\cite{leinowustholz,infer}. We found no evaluation of verification tools on random
samples of functions with confidence intervals or a pre-registration, in recent papers on LLM-based verification and in
the literature they cite; one evaluation samples 70 lemmas at random for an ablation~\cite{autorocq}.

%% file: sec-limits.tex
\section{Limitations}
\label{sec:limits}

\paragraph{What the migration theorems cover.} The theorems are about records in memory,
so they say nothing about opening real data sets, record locking or the job control that runs the programs. The bounds
($\aRustBound$ and $\aJavaBound$ records, and the domains of Table~\ref{tab:programs}) are part of every statement. The total-correctness theorems for Java are proved on the termination version of JimpleLean, and those of CBSTM03A on a
later version (Appendix~\ref{app:pins}). The eight programs are small batch programs, 129 to 619
lines each, and the online programs of CardDemo, which use CICS, are out of scope.

\paragraph{Trusted front ends and translations.} A theorem is about the terms that a front end and a generator
produced. None of the front ends is verified, and Aeneas's translation of Rust is trusted. The differential tests
exercise each pipeline end to end, but a front-end error that the tests miss would make a theorem concern a different
program.

\paragraph{Validation by testing.} Agreement with a reference implementation supports, but does not prove, that a
semantics matches its language. GnuCOBOL is the only COBOL implementation we could run. Where GnuCOBOL deviates from IBM's documented behaviour, the semantics follows the IBM manuals, and the generators of
the differential tests leave out the classes of programs in which the two differ. Each tester also compares only part of a program's state: the arithmetic tester keeps one flag for the
outcomes of conditions and size errors, the file tester compares only the failing statement of a program that stops at
an abend, the \code{UNSTRING} tester compares only receivers, delimiters and counts, and the string testers start their
counters at zero. A
later version of the testers without these limits finds one more difference, in a class where GnuCOBOL departs from
IBM and the semantics follows IBM.

The COBOL tests of Table~\ref{tab:fidelity} use GnuCOBOL's conventions for characters and signs, not the IBM variant used in the theorems. The exploratory run in the IBM variant tests the construct classes used in the theorem programs, with the exceptions below. Apart from CBSTM03A with CBSTM03B, it does not run the programs themselves. Both statements and the list that follows come from the coverage list of the COBOL maintainer session. The run leaves untested the clock in CBACT04C and CBTRN02C, the \code{INITIALIZE} statements of three programs, CBACT01C's
assembler call and variable-length file, the exact edited pictures of CBTRN03C and the walk of CBSTM03A through the
address space. Two gaps remain in every version of the testers. GnuCOBOL's indexed files keep record keys in native
byte order under every flag set we tried, so the order of keys is not tested. And seven \code{DISPLAY} operands of the
theorem programs, five in CBACT01C and two in CBTRN03C, are signed zoned-decimal items, and the semantics prints their stored bytes with the sign overpunched on the last
digit, as IBM Enterprise COBOL does under its default option
\code{DISPSIGN(COMPAT)}. GnuCOBOL prints a separate sign under every option we tried, the IBM-variant run included, so
no differential test checks these outputs, only the stored bytes; a build with \code{DISPSIGN(SEP)} would print them
differently.

\paragraph{Known defects of the COBOL and Java semantics.} At the version used for our theorems, the NIST suite and the
differential tests found front-end bugs and defects of the COBOL semantics. The COBOL maintainer session reported more,
some of them after our checks, among them departures from IBM's rules for the digits that intermediate results carry.
Of the ten programs covered by this version, only CBACT04C reaches one of these defects. One of its statements
divides under a rule for the places of a quotient that differs from IBM's, and the stored value is the same under both
rules for every input, provided that IBM truncates the extra places of the intermediate result. We base the claim that only CBACT04C reaches one of these defects on our own scans, except for six defects and
departures reported after our checks. For those six, the claim rests on the maintainer session's report, and our scan
of the divisions supports that report for one of them. The technical
report~\cite{fvtechreport} describes each defect, its exposure and the later snapshots of coblean. In our exploratory re-checks,
these snapshots fix each defect or stop with a fault where it would apply, with two exceptions. They keep the rule for quotients in
the form of CBACT04C's computation, and they fix the read position only for files declared with dynamic access. A later Java tester found a wrong
library model of \code{Double.compare} for NaN, which no Java theorem that we report calls.

\paragraph{The C semantics.} The C and C++ results of Section~\ref{sec:further} rest on a C semantics with known
defects. At the versions behind them, memory holds typed elements, not bytes, so a load or store of a scalar of another
width than the element it reaches, such as a word read from a character array, reads or writes one element where C
reads or writes bytes; we call this the one-element meaning. Type punning through a union, some pointer arithmetic, the copying of objects of classes with non-trivial copy or
move constructors or destructors when they are passed or returned by value, and reads of globals that a unit only
declares are not modelled as the languages define them either; the C library models have gaps, and the semantics
defines several operations that C leaves undefined. Those results hold only for code without such accesses and
operations. The technical report lists these and the other defects, what scans of the ClangIR on the paths related by the results find, and where the scans cannot decide; a later version of the semantics fixes the defects on our tests, up to gaps that it labels.

\paragraph{The model and the protocol.} The translations were produced by one commercial LLM, accessed through its API with
fixed settings (Appendix~\ref{app:llm}). Its output is not deterministic, and a newer model may err differently. We ran three seeds of the input generator per arm (one for the second Java guide), each with its own translation run. We report every run, and the statistics leave out only one of these runs, because the runner's resource cap killed its first
attempt. The error rates are computed over 92 runs on eight programs, and no interval in this paper accounts for the clustering of units or of runs by program, or for run-to-run
variation. Most root causes were labelled by a model and the others from their build errors, from a fixed list, and we did not check the labels against a second labeller. The style guides are the same for every
program and restate IBM's file-status rules, which a plain prompt leaves to the model. The second Java guide was added
after the proofs of three first-guide translations stalled, but it constrains only the structure of the code.

%% file: sec-conclusion.tex
\section{Conclusion}
\label{sec:conclusion}

Kernel-checked proofs that LLM translations of whole COBOL batch programs behave like our semantics of the originals on
every admissible input are within reach. Every standalone batch program of CardDemo that our front end covered at the version of the study now has a Rust and a
Java translation with such a theorem. The theorems are relative to our semantics of the original. For Java they state
partial correctness, and on a later version of our Java semantics the Java translations are also proved totally
correct. The proofs did not
replace testing, which found every behavioural error of the translations that we know of. Instead, they turned translations that passed the tests into translations
with a guarantee over all admissible inputs, and the proof work, not the translation, dominated the cost. The main limitation is the trusted base. The theorems trust the front ends, our statement generator, our semantics of
COBOL and Java and Aeneas's translation of Rust. The COBOL semantics is tested against GnuCOBOL and, in the IBM conventions used in the theorems, only in an exploratory run with listed gaps. It is not tested against
IBM's compiler. Covering the remaining batch
programs of CardDemo would widen the study, and testing the semantics against an IBM compiler would narrow its main
limitation.

%% file: sec-appendix.tex
\section{Versions}
\label{app:pins}

Lean is v4.35.0 throughout. The versions listed are those of our frozen copies, on which our own checks ran; the technical report~\cite{fvtechreport} lists the versions behind most other results.

\begin{itemize}
\item Migration theorems: equiv-lean \code{751764f}, whose migration modules are byte-identical to those we checked at
\code{a572cf6}, with the COBOL semantics of the coblean snapshot \code{20261024T2306Z}, JimpleLean
\code{20261025T0149Z}, Charon \code{de8736f} and Aeneas \code{fdebf20}. AWS CardDemo at \code{59cc6c2f}. GnuCOBOL
3.2.0, JDK 17, Soot 4.7.1.
\item Termination of the Java translations: equiv-lean \code{9f0e5fb} with JimpleLean \code{20261025T2312Z}, the
termination version. The composite theorems: equiv-lean \code{ba05f6e}, on the same versions. The refutations of three
mutants' statements: equiv-lean \code{47d9ce3}, with JimpleLean \code{20261025T2312Z}.
\item CBSTM03B: coblean snapshot \code{pin2306Z-cbstm03b-20261027T0112Z}; its translations: equiv-lean \code{cc9e349}
(partial correctness for Java) and \code{0fd209e} (total correctness), with JimpleLean \code{20261025T2312Z} and Aeneas
\code{fdebf20}. CBSTM03A with CBSTM03B: snapshot \code{pin2306Z-cbstm03ab-20261027T1251Z}; its translations: equiv-lean
\code{a50f10e} (Rust) and \code{8ed869e} (Java), on the versions of the joint build. CSUTLDTC: snapshot
\code{pinM3-csutldtc-20261027T2010Z}, on the semantics of snapshot \code{20261027T2008Z}. COBSWAIT: snapshot
\code{pinM7-cobswait-20261028T0554Z}, on the semantics of snapshot \code{20261028T0551Z}.
\item The joint build, which builds the migration theorems together with later results: equiv-lean \code{04d2599}, with cirlean \code{e6ac99a}, JimpleLean \code{20261026T2035Z}, StrictTS
\code{a15926a}, coblean \code{20261024T2306Z} and Aeneas \code{fdebf20}; the composite theorems and the refutations are
added in \code{89806a8} and \code{b46c478}, which change no file of \code{04d2599}.
\item C semantics: the three later versions of Sections~\ref{sec:validation} and~\ref{sec:limits} are cirlean
\code{e6ac99a}, \code{424e821} and \code{7c73739}; the last is the one frozen after the runs behind our theorems.
\item C to Rust: equiv-lean \code{751764f}, cirlean \code{28e2380}, ClangIR from llvm-project \code{4955d32b}, Charon
\code{de8736f} and Aeneas \code{fdebf20}, tiny-regex-c \code{f2632c6}. jsmn: equiv-lean \code{373874f} with the same
tools, jsmn \code{25647e6}. Adler-32: equiv-lean \code{ff07aac} with the same tools, zlib 1.3.1 (\code{51b7f2ab}).
\end{itemize}

\section{Pre-registrations}
\label{app:prereg}

The migration study and its measurement of translation errors followed a fixed protocol (Section~\ref{sec:protocol})
but had no pre-registration. The studies in the table below are pre-registered: a file with the procedure, the outcomes
and the analysis was frozen before the runs it governs, together with a SHA-256 manifest of its input files (samples,
commit lists, selection tools), and addenda fixed the samples and inputs left open by a file, each frozen before the
runs it governs. Later decisions went into an append-only deviation log, and each is reported where it affects a
number. For a run with \emph{inputs recorded}, the inputs and the tool commit were fixed and hashed before it started,
but no analysis was frozen. A result is \emph{exploratory} if it lies outside the migration study and every pre-registration and we logged it as such, with its date, in the deviation log, where such results are tagged ``labelled''. The files, the log and their SHA-256 hashes are in the artifact. Because
no hash was deposited with a third party, this record is self-attested.

\begin{center}
\small
\begin{tabular}{lll}
\toprule
File & Study & Frozen (UTC) \\
\midrule
\code{PREREG\_C\_v2.md} & security fixes, proof reuse & 2026-10-24 \\
\code{PREREG\_D\_v2.md} & random samples, first run & 2026-10-24 \\
\code{PREREG\_C1b\_v1.md} & security fixes, second pass & 2026-10-25 \\
\code{PREREG\_D2\_v1.md} & random samples, second run & 2026-10-25 \\
\code{PREREG\_T\_v1.md} & Thrift & 2026-10-25 \\
\code{PREREG\_M\_v1.md} & mutants of the semantics & 2026-10-25 \\
\code{PREREG\_N\_v1.md} & NIST COBOL85 & 2026-10-25 \\
\code{PREREG\_H\_v1.md} & fuzz harnesses & 2026-10-25 \\
\code{PREREG\_V\_v1.md} & LLVM test programs & 2026-10-25 \\
\bottomrule
\end{tabular}
\end{center}

\section{Model settings}
\label{app:llm}

All model calls go to one commercial LLM through its API, in October 2026, with a fixed reasoning-effort setting and at
most 64,000 output tokens per call. Translation runs allow at most 10 attempts and \$15 each, with 60 fresh generated
cases per round and 300 for the final check, and seeds 1 to 3 for the input generator. The root-cause labels were produced by further calls with a fixed prompt, one per run in 30 of the 32 runs with behaviour
repairs; repairs that only fixed build failures were labelled from the build error, without a model call. In the security-fix and sample studies, the orchestrator uses the
same model for contracts, invariants and proof scripts, with three proposals per proof. The proofs of the migration
theorems were written by LLM agents and checked by Lean (Section~\ref{sec:effort}).